\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hmargin=1.07in,top=0.95in,bottom=0.95in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A thin asymptotic basis with sublogarithmic representation function},
  pdfauthor={Asaka Astronage}}
\newtheorem*{mainthm}{Theorem L}
\newtheorem*{thincor}{Corollary T}
\newtheorem*{mincor}{Corollary M}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\growth}{g}
\newcommand{\code}[1]{\textnormal{\texttt{\detokenize{#1}}}}
\title{A thin asymptotic basis with sublogarithmic\\ representation function}
\author{Asaka Astronage}
\date{4 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We construct a set \(S\) of positive integers such that every sufficiently
large \(n\) has between one and \(C\log n/\log\log n\) ordered representations
as a sum of two elements of \(S\). The same set satisfies
\(\#(S\cap[1,x])=O(\sqrt{x})\). This answers a question of Erd\H{o}s
from 1956 for sums of two terms and disproves his proposed logarithmic
lower bound from 1989. At each scale, a product of finite-field parabola
constructions supplies all required sums. Vertical translations depending
on the preceding coordinates control representations involving any earlier
stage. A modification using a fixed set of digits gives a minimal
asymptotic basis with both bounds. The pointwise bound and thinness for
the original construction have been verified in Lean~4.
\end{abstract}

\section{Introduction}

For \(A,B\subseteq\N=\{0,1,2,\ldots\}\), write
\[
 r_{A,B}(n)=\#\{(a,b)\in A\times B:a+b=n\},\qquad r_A(n)=r_{A,A}(n).
\]
We use the same notation in finite abelian groups. A diagonal pair counts
once, and a pair of distinct summands counts in both orders. An
\emph{asymptotic basis of order two} is a set \(A\) for which \(r_A(n)>0\)
for every sufficiently large \(n\). Erd\H{o}s and Tur\'an conjectured that
\(\limsup_{n\to\infty}r_A(n)=\infty\) for every such basis
\cite[p.~215]{et}. This is Erd\H{o}s Problem~\#28 \cite{bloom}.

Erd\H{o}s constructed a basis with \(r_A(n)=O(\log n)\) in 1954
\cite{erdos54}. His probabilistic construction of 1956 gives
\(r_A(n)\asymp\log n\) for every sufficiently large \(n\)
\cite[p.~131, (6)]{erdos56}. On p.~132 he asked whether eventual
coverage is compatible with \(o(\log n)\) representations, for sums of
\(k\) terms. For fixed \(k\ge2\), Erd\H{o}s and Tetali later obtained
two-sided logarithmic bounds counting representations
\(a_1<\cdots<a_k\) \cite[Theorem~1]{tetali}. For \(k=2\),
Kolountzakis gave a deterministic algorithm, polynomial in \(x\), to
enumerate the elements up to \(x\) of a basis with two-sided logarithmic
bounds \cite{kol}. Here we improve the upper bound for \(k=2\).

\begin{mainthm}
There exist a set \(S\subseteq\{1,2,\ldots\}\), a constant \(C>0\),
and an integer \(n_0\) such that for every \(n\ge n_0\),
\[
               1\le r_S(n)\le C\,\frac{\log n}{\log\log n}.
\]
\end{mainthm}

All logarithms are natural. We write \(g(x)=\log x/\log\log x\) for
large \(x\), and \(A(x)=\#(A\cap[1,x])\) for a set of positive integers.
Since \(0\le r_S(n)/\log n\le C/\log\log n\) eventually, this ratio tends
to zero. This answers Erd\H{o}s's 1956 question in order two and gives
a counterexample to the conjecture in \cite[p.~181, (2)]{erdos89} that
the limsup of the ratio is positive for every basis. The original
unboundedness conjecture remains open. Hesse proved the lower bound
\(\limsup r_A(n)\ge8\) \cite{hesse}.

Ruzsa's Problem~2.8 asks for
positive constant multiples of \(g(n)\) as \emph{both} upper and lower
bounds for all large \(n\) \cite[pp.~77--78]{ruzsa89}. Helm recorded the
upper-bound question separately \cite[p.~10]{helm}.

\begin{thincor}
The same set \(S\) in Theorem~L can be chosen to satisfy
\(S(x)=O(\sqrt{x})\).
\end{thincor}

Every asymptotic basis has \(A(x)^2\ge x-O(1)\), by counting the pairs
needed for the sums up to \(x\). Thus Corollary~T attains the smallest
possible order of growth for \(S(x)\). It also disproves the conjecture
in \cite[p.~182, (10)]{erdos89} that every thin basis of order two has
\(\limsup r_A(n)/\log n=\infty\), as well as the stronger suggestion (11)
on the same page. In fact \(S(X)^2=O(X)\) bounds the total number of
representations with sum at most \(X\), so this witness cannot satisfy a
lower bound tending to infinity at every large integer.

\begin{mincor}
There exists a minimal asymptotic basis \(A\) of positive integers of
order two for which \(A(x)=O(\sqrt{x})\) and \(r_A(n)=O(g(n))\) for all
sufficiently large \(n\).
\end{mincor}

Minimality means that removing any one element destroys infinitely many
sums. Nathanson constructed thin minimal bases of order two using binary
expansions \cite{nath,nathsurvey}. Corollary~M adds the pointwise
representation bound. We obtain \(A\) by modifying \(S\). Whether this
particular \(S\) contains a minimal subbasis is a separate question.

\paragraph{Finite-field constructions and pointwise bounds.}
Ruzsa constructed a complete basis with bounded square mean of \(r_A\)
using finite-field bases \cite{ruzsa90}. The planar ingredient we use
is the three-parabola construction of Tang \cite[Lemma~2.3]{tang},
who credits the sum bound to Chen \cite{chen}. Yang used the same curves, affine maps,
digit corrections and a union of stages to obtain a thin complete basis
with \(\sum_{n\le x}r_A(n)^4=O(x)\) and
\(\max_{n\le x}r_A(n)\asymp x^{1/4}\)
\cite[Theorem~1.1 and Lemma~3.1]{yang}. Jain, Pham, Sawhney and Zakharov
used modular bases to give an explicit complete basis with
\(r_A(n)\ll n^{c/\log\log n}\) \cite[Theorem~1.1]{jain}.
Kuang and Wang obtained \(1\le r_A(n)\ll\log\log n\) on a set of density
one \cite[Theorem~1.4]{kuang}. The quantifier in Theorem~L includes the
exceptional targets that a density-one estimate may leave uncontrolled.

A related two-set construction of Howe, Huffman, Kohlmeyer and Kruer
gives additive complements \(A,B\) with \(a_i/b_i\to1\) and uniformly
bounded \(r_{A,B}\) \cite[Theorem~1.1]{howe}. On passing to \(A\cup B\)
one must also bound the self-sums of both sets. For a single basis,
T\'afula's independent-inclusion model motivates a logarithmic lower
bound \cite[Theorem~1.5 and Conjecture~1.6]{tafula}. Theorem~L gives a
counterexample to the conjecture for the unweighted binary sum.

\paragraph{How the maximum is controlled.}
The two requirements on a new stage \(T\) are different. Its internal
sums must cover a whole interval, whereas its sums with the union \(P\)
of earlier stages must have small multiplicity. Estimating these earlier
stages separately would introduce a growing number of terms. Translating \(T\) as a
whole only translates the function \(r_{P,T}\) and leaves its maximum
unchanged. Instead we use sixteen successive planes. Each pair of
admissible prefixes can be extended to represent any prescribed next
plane, whatever the vertical translations in that plane. We may therefore
choose a different translation at each prefix while preserving coverage.
After thirteen planes, a change of coordinates confines the remaining old
points over each prefix to a line. At most six of them can survive the
last three planes. A finite counting argument with this uniform bound
gives the factor \(\log p/\log\log p\) at scale \(p\).

Coverage within each stage is algebraic. The choices needed to bound mixed
sums are proved to exist by averaging over finite sets. One may fix a
stage deterministically by ordering the finitely many admissible choices
and taking the first one that minimizes the maximum mixed count.
Sections~\ref{sec:lift} and~\ref{sec:union} pass to positive integers.
For Section~\ref{sec:min} it matters that every large integer has a
representation with both summands comparable in size to their sum.

\section{A basis in a product of planes}\label{sec:rows}
Write \(K=\F_p\) and \(V_i=(K^2)^i\). A point of \(V_i\) will be called
a word of length \(i\). For \(s\subset K\) and \(c\in K\) put
\[
                 \Gamma_c=\{(x,ax^2+c):x\in K,\ a\in s\}.
\]

\begin{lemma}\label{lem:rows}
For every prime \(p\ge11\) one can choose at most three nonzero
coefficients \(s\) so that for any \(c,c'\in K\) and \(v\in K^2\),
\(1\le r_{\Gamma_c,\Gamma_{c'}}(v)\le18\). Each row \(\Gamma_c\) has
at most \(3p\) points and meets any affine line in at most six points.
\end{lemma}
\begin{proof}
There are \((p-1)/2>3\) nonsquares, so choose one, \(w\), outside
\(\{-1,-3,-1/3\}\). Put \(A=1+w\),
\(\theta=2w/A\), and \(s=\{1,w,\theta\}\). Every sum of two coefficients
is nonzero. For the mixed sums involving \(\theta\), use
\(1+\theta=(1+3w)/A\) and \(w+\theta=w(w+3)/A\).

Fix the horizontal sum \(h\), subtract the two vertical shifts, and put
\(m=wh^2/A\). The branches \(1,w\), with first horizontal coordinate
\(wh/A+t\), give vertical sums \(m+At^2\). The two branches
\(\theta,\theta\), with first horizontal coordinate \(h/2+At/2\), give
\(m+wAt^2\). These exhaust \(K\) by the two square classes.
For fixed coefficients \(a,b\), the equation for the first horizontal
coordinate has leading coefficient \(a+b\ne0\) and at most two roots.
This gives at most \(2\cdot3^2\) ordered representations. A vertical line
meets each branch once, and substitution of a nonvertical line gives a
quadratic with nonzero leading coefficient. Summing over branches gives
the line bound. Counting the choices of \(x\) and \(a\) gives the size bound.
\end{proof}

Multiplying these three coefficients by \(1+w\) gives
\(\{1+w,w(1+w),2w\}\), Tang's normalization \cite[Lemma~2.3]{tang}.
Multiplying them by \(1+1/w\) gives Yang's
\(\{1+1/w,1+w,2\}\) \cite[Lemma~3.1]{yang}. The elementary quadratic count above suffices for both the multiplicity
bound and the line-intersection bound.

Fix \(s\) as in Lemma~\ref{lem:rows} and write \(\pi_i z\) for the first
\(i\) planes of \(z\).
Here \(d\) is the number of planes. A table consists of functions \(F_i:V_i\to K\) for \(0\le i<d\).
With plane indices starting at zero, let
\[
       T(F)=\{z\in V_d:z_i\in\Gamma_{F_i(\pi_i z)}\ (0\le i<d)\}.
\]
\begin{lemma}\label{lem:paths}
For any two such tables \(F,H\) and all \(v\in V_d\),
\(1\le r_{T(F),T(H)}(v)\le18^d\). Any affine line meets \(T(F)\)
in at most six points.
\end{lemma}
\begin{proof}
The empty pair of prefixes gives one representation at depth zero.
Once a pair of prefixes represents \(\pi_i v\), both vertical shifts
in plane \(i\) are fixed. Lemma~\ref{lem:rows} gives between one and
eighteen extensions for the specified plane sum. Induction gives both
bounds. On a line with nonzero direction take the first plane where the
direction is nonzero. The preceding prefix is constant, so the shift
in this plane is fixed. The projection of the line onto this plane is
injective and Lemma~\ref{lem:rows} bounds the intersection there.
A constant parametrization accounts for at most one point.
\end{proof}

\section{Choosing coordinates for the old points}
For a fixed target \(v\), a point of the new set can be paired with an
old point precisely when it belongs to \(v-D\). We seek coordinates in
which all these reflected translates have small fibers over short
prefixes and lie on lines over long prefixes. Both properties follow
from collision counts for \(D\) itself.
Now fix \(d=16\), \(V=V_{16}\), a positive integer \(A\), and
\(D\subseteq V\) with \(w=\card D\le Ap^{16}\). For a linear map
\(G:V\to V\), let \(m_i(q)=\#\{a\in D:\pi_i Ga=q\}\) and define
\[
 E_i(G)=\sum_{q\in V_i}(m_i(q)-w/p^{2i})^2.
\]
Let \(J_i(G)\) count ordered triples \((a,b,c)\in D^3\) with
\(b-a,c-a\) linearly independent and all three projected images equal.

\begin{lemma}\label{lem:moments}
If \(p>38\), some \(G\in\operatorname{GL}(V)\) satisfies
\[
 E_4(G)\le 19Ap^{16},\qquad
 J_i(G)\le 19(Ap^{16})^3/p^{4i}\quad(0\le i\le16).
\]
\end{lemma}
\begin{proof}
Average over all linear endomorphisms. For nonzero \(x\), the evaluation
\(G\mapsto \pi_i Gx\) is onto \(V_i\). For independent \(x,y\), their
joint evaluation is onto \(V_i^2\). Indeed one lifts the prescribed values
and extends the assignment on a basis. These are additive homomorphisms
with equal-size fibers. The respective zero probabilities are \(p^{-2i}\)
and \(p^{-4i}\). Expanding \(E_i\) gives the number of ordered collisions
(including the diagonal) minus \(w^2/p^{2i}\). The expected number of collisions is \(w+w(w-1)p^{-2i}\), so
\(\E E_i=w(1-p^{-2i})\le w\). Summing the two-vector probability over the eligible
triples gives \(\E J_i\le w^3/p^{4i}\). At full depth the one-vector
count also gives \(\E\card{\ker G}=1+(p^{32}-1)/p^{32}\le2\).

Kernel size, \(E_4\), and the seventeen \(J_i\) give nineteen
nonnegative tests. Divide each by its positive budget \(2\), \(Ap^{16}\),
or \((Ap^{16})^3/p^{4i}\), respectively. The sum has mean at most
nineteen, so one map satisfies every budget with multiplier nineteen.
Its kernel has at most \(38\) elements. Any nonzero kernel vector would
have \(p\) distinct scalar multiples there. Thus this map is invertible.
\end{proof}

\begin{lemma}\label{lem:coords}
If \(p>40A+38\), there are \(G\in\operatorname{GL}(V)\) and \(B=40A\)
with the following properties.
\begin{enumerate}
\item Every depth-four fiber has size at most \(Bp^8\).
\item At any depth \(0\le i\le16\), if \(e\ge1\) is an integer and
\(4i+3e\ge48\), every fiber has size at most \(Bp^e\).
\item Every fiber of \(a\mapsto\pi_{13}Ga\) on \(D\) lies in an affine line
(allowing a single point or the empty set).
\end{enumerate}
The same size and line bounds hold for the prefix fibers of
\(W_v=G(v-D)\), simultaneously for every \(v\in V\).
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:moments}. At depth four, each multiplicity is at most
\(w/p^8+\sqrt{19Ap^{16}}\le Bp^8\).
In a fiber of size \(m>p\), each of the \(m(m-1)\) ordered pairs of
distinct points determines a line containing at most \(p\) points.
The fiber therefore contributes at least \(m(m-1)(m-p)\) noncollinear
ordered triples.
Set \(b=20Ap^e\ge p\). Under the exponent condition \(J_i\le b^3\),
whereas \(m>2b\) would give more than \(b^3\) triples from this fiber
alone. At depth thirteen \(J_{13}\le19A^3/p^4<1\).
If a fiber has two distinct points, every other point therefore belongs
to their line. Finally \(a\mapsto G(v-a)\) maps the fiber
\(\pi_i Ga=\pi_i Gv-q\) bijectively onto the fiber with prefix \(q\)
in \(W_v\), carrying lines to lines.
\end{proof}

\section{One table for all targets}
Fix the slopes from Lemma~\ref{lem:rows} and coordinates from
Lemma~\ref{lem:coords}. Write \(N_l(v;F)\) for the number of points of
\(W_v\) that pass the first \(l\) conditions of \(T(F)\). Points with a
common prefix still count separately. In constructing planes
\(l,\ldots,l+k-1\), assign each prefix \(q\in V_l\) one vector of shifts
\(a_q\in K^k\). All continuations of \(q\) use its \(j\)-th shift in
plane \(l+j\). This gives a table of the required triangular form.

\begin{lemma}\label{lem:block}
Fix the first \(l\) conditions and a block of length \(k\), with
\(l+k\le16\). For each \(v,q,a\), let \(Y_{v,q}(a)\) count points of
\(W_v\) with prefix \(q\) that pass both the previous conditions and the
block with shifts \(a\). Suppose \(Y_{v,q}(a)\le b\), where \(b>0\).
If \(N_l(v;F)(\card{s}/p)^k\le\mu\) for every \(v\), and real numbers \(t\ge0\) and \(z\)
satisfy
\begin{equation}\label{eq:budget}
       p^{32}\exp\!\left(\frac{(e^t-1)\mu-tz}{b}\right)<1 ,
\end{equation}
then there is a single block extension with \(N_{l+k}(v)<z\) for every \(v\).
\end{lemma}
\begin{proof}
Choose the \(a_q\) independently and uniformly. For a given point, each
plane \((x,y)\) allows at most \(\card{s}\) shifts, namely \(y-ux^2\) with
\(u\in s\). Hence at most \(\card{s}^k\) shift vectors accept the point.
Summing over previously surviving points gives
\(\sum_q\E Y_{v,q}(a_q)\le N_l(v;F)(\card s/p)^k\le\mu\).
Partition by the starting prefix to get \(N_{l+k}(v)=\sum_qY_{v,q}(a_q)\).

For \(0\le y\le b\), convexity gives
\(e^{ty/b}\le1+(e^t-1)y/b\). Multiply the resulting bounds on the row
means, using independence across \(q\) and \(1+u\le e^u\). For fixed
\(v\) this gives \(\E e^{tN_{l+k}(v)/b}\le e^{(e^t-1)\mu/b}\).
On the event \(N_{l+k}(v)\ge z\) the exponential is at least \(e^{tz/b}\).
The sum of these tail bounds over the \(p^{32}\) targets is strictly below
one by \eqref{eq:budget}. The same table consequently works for every target.
All probabilities here are normalized counts on a finite product.
\end{proof}

\begin{lemma}\label{lem:prefix}
For \(p>4096\), one table \(F\) satisfies \(N_{13}(v;F)\le C_{13}p^3\)
for all \(v\). Here \(C_{13}\) depends only on \(B\).
\end{lemma}
\begin{proof}
Give the first four planes zero shifts. There are at most \((3p)^4\)
accepted prefixes, each with at most \(Bp^8\) points by
Lemma~\ref{lem:coords}. Thus \(N_4\le81Bp^{12}\), uniformly in \(v\).

For the induction, the first column below specifies a block. The exponent
\(e\) gives the parent fiber bound \(Bp^e\) at its \emph{starting} depth.
The last two columns are the exponents in the bounds on the numbers of
surviving points at the two ends.
\begin{center}
\begin{tabular}{cccc}
\toprule
depths \(l\to l+k\) & \(e\) & input \(k+e+1\) & output \(e+1\)\\
\midrule
\(4\to7\)   & 8 & 12 & 9\\
\(7\to8\)   & 7 & 9  & 8\\
\(8\to9\)   & 6 & 8  & 7\\
\(9\to11\)  & 4 & 7  & 5\\
\(11\to13\) & 2 & 5  & 3\\
\bottomrule
\end{tabular}
\end{center}
The first fiber bound is the depth-four estimate. For the other four,
\(4l+3e\ge48\), so Lemma~\ref{lem:coords} applies to every \(W_v\).
Each row contributes at most \(b=Bp^e\), even before the new constraints
are imposed. An input bound \(Cp^{k+e+1}\) gives the mean budget
\(\mu=C3^kp^{e+1}\) by Lemma~\ref{lem:block}. Set \(t=1\) and
\(z=(2C3^k+B)p^{e+1}\). Since \(\exp(1)-1<2\), the exponent in
\eqref{eq:budget} is at most \(-p\), and \(p^{32}e^{-p}<1\) for
\(p>4096\). This gives the next uniform bound with coefficient
\(2C3^k+B\). Each step fixes its block before choosing the next one.
The last line gives the assertion.
\end{proof}

\begin{lemma}\label{lem:terminal}
Under the preceding hypotheses, one completion through depth sixteen
satisfies \(N_{16}(v)\le C_A\growth(p)\) simultaneously for all \(v\).
\end{lemma}
\begin{proof}
Keep the first thirteen planes from Lemma~\ref{lem:prefix}. For each
\(q\in V_{13}\) and each choice of three shifts, its surviving points lie
in one line by Lemma~\ref{lem:coords}. Extending the fixed table with
these same three shifts over every depth-thirteen prefix gives a complete
triangular table containing all the row's surviving points. By Lemma~\ref{lem:paths} the row
therefore contributes at most six. Only the shifts at different starting prefixes are chosen independently.
Summed over all prefixes, the mean contributions are bounded by
\(\mu=C_{13}p^3(3/p)^3=27C_{13}\).
Take \(b=6,\ t=\log\log p,\ z=(\mu+204)\log p/t\) in
Lemma~\ref{lem:block}. As \(e^t=\log p\), the left side of
\eqref{eq:budget} equals
\[
            p^{32}\exp\bigl((-204\log p-\mu)/6\bigr)
                    =p^{-2}e^{-\mu/6}<1 .
\]
This proves the assertion with \(C_A=\mu+204\), since \(B=40A\).
\end{proof}

\begin{prop}\label{prop:finite}
For every real \(C_0\) there are \(C>0\) and a threshold \(p_\star\), both
depending only on \(C_0\), such that for each prime \(p\ge p_\star\) and
every \(D\subseteq V\) of size at most \(C_0p^{16}\), there is a
set \(U\subseteq V\) with \(U+U=V\) and, for all \(v\in V\),
\[
                1\le r_{U,U}(v)\le 18^{16},
           \qquad r_{D,U}(v)\le C\growth(p).
\]
\end{prop}
\begin{proof}
Choose an integer \(A\ge\max(1,C_0)\) before \(p,D\), and take \(p\)
above both thresholds in Lemmas~\ref{lem:coords} and~\ref{lem:prefix}.
For the \(G,F\) just constructed set \(U=G^{-1}T(F)\). Applying \(G\)
to both summands gives \(r_{U,U}(v)=r_{T(F),T(F)}(Gv)\), bounded above
and below by Lemma~\ref{lem:paths}. In particular \(U+U=V\).
The bijection \(a\mapsto G(v-a)\) from \(D\) to \(W_v\) restricts to a
bijection from the admissible first summands onto \(W_v\cap T(F)\).
Thus \(r_{D,U}(v)=N_{16}(v)\), to which Lemma~\ref{lem:terminal} applies.

\end{proof}

\section{From words to a stage of positive integers}\label{sec:lift}
Let \(M=p^{32}\), write \(\bar n\) for reduction modulo \(M\), and
flatten a word into digits \(x_0,\ldots,x_{31}\) by listing its sixteen
horizontal coordinates first, then its sixteen vertical coordinates.
With \([x_i]_p\in[0,p)\) the standard representative, put
\[
 E(x)=\sum_{i=0}^{31}[x_i]_p p^i \pmod M,\qquad
 H=\left\{\sum_{i=0}^{31}\epsilon_i p^{i+1}\pmod M:
                         \epsilon_i\in\{0,1\}\right\}.
\]
The base-\(p\) expansion makes \(E:V\to\Z/M\Z\) a bijection.
The error in additivity is controlled by \(H\), which contains zero
and has size at most \(h=2^{32}\).

\begin{lemma}\label{lem:digits}
For any \(x,y\in V\) there is \(h_0\in H\) with
\(E(x)+E(y)=E(x+y)+h_0\). For \(C_U=E(U)-H\), the identity \(U+U=V\)
implies \(C_U+C_U=\Z/M\Z\). More generally, for correction sets
\(L_0,R_0\subseteq\Z/M\Z\) and a bound \(r_{D,U}(v)\le K_0\) for every \(v\),
\[
       r_{E(D)-L_0,\,E(U)-R_0}(t)
                    \le |L_0|\,|R_0|\,|H|\,K_0 .
\]
\end{lemma}
\begin{proof}
For each digit take the quotient and remainder of \([x_i]_p+[y_i]_p\)
on division by \(p\). The quotient is zero or one and the remainder
represents \((x+y)_i\). Summing with weights \(p^i\) proves the identity.
The top overflow contributes zero modulo \(M\). Given \(t=E(x+y)\) with
\(x,y\in U\), write it as \((E(x)-0)+(E(y)-h_0)\).
For the count, fix \(\ell\in L_0,\rho\in R_0,h_0\in H\).
A representation \(t=(E(x)-\ell)+(E(y)-\rho)\) having this overflow
satisfies \(x+y=E^{-1}(t+\ell+\rho-h_0)\). This fixes a group target.
At most \(K_0\) choices of \(x\) can occur, and each yields just one
first residue \(E(x)-\ell\). Taking the union over the three choices
proves the inequality even when a residue admits several corrections.
\end{proof}

For any set of residues \(C\) and integer \(L\ge0\), put
\[
 T_L(C)=\{jM+[c]_M:1\le j\le L+1,\ c\in C\}.
\]
This set consists of the integers in \([M,(L+2)M)\) whose residue lies in \(C\).
\begin{lemma}\label{lem:lift}
If \(C+C=\Z/M\Z\), then \(T_L(C)+T_L(C)\) contains all integers in
\([3M,(2L+3)M)\). Moreover, let finite sets \(P,T\subseteq\N\) reduce
into \(R,C\) respectively. If \(a<KM\) for every \(a\in P\), where
\(K\) is a nonnegative integer, then for all \(n\)
\[
                   r_{P,T}(n)\le K r_{R,C}(\bar n).
\]
\end{lemma}
\begin{proof}
Given \(n\) in the displayed interval, choose \(c,d\in C\) with
\(c+d=\bar n\). Their representatives sum to
\([\,\bar n\,]_M+uM\), \(u\in\{0,1\}\). The quotient still required is
\(\lfloor n/M\rfloor-u\in[2,2L+2]\), a sum of two integers from
\([1,L+1]\). This gives two actual summands in \(T_L(C)\).
For the second assertion, each admissible first residue for \(\bar n\)
has at most \(K\) representatives in \([0,KM)\). For each such first
integer \(a\), the second must be \(n-a\).
\end{proof}

\begin{prop}\label{prop:stage}
Fix \(L=16\cdot8^{32}\) and put \(J=(L+1)h18^8\),
\(H_s=(L+2)h^3 18^{16}\), \(H_m=(L+2)h^2\). There are \(C>0,p_\star\)
such that for every prime \(p\ge p_\star\) and finite old set
\(P\subseteq[0,(L+2)M)\cap\N\) with \(\card P\le Jp^{16}\),
one can choose a stage \(T\) satisfying
\[
\begin{gathered}
 |T|\le Jp^{16},\qquad T\subseteq[M,(L+2)M),\qquad
 [3M,(2L+3)M)\cap\N\subseteq T+T,\\
 r_{T,T}(n)\le H_s,\qquad r_{P,T}(n)\le H_m C\growth(p)\quad(n\in\N).
\end{gathered}
\]
\end{prop}
\begin{proof}
Reduce \(P\) to its set \(R\) of distinct residues, and take
\(D=E^{-1}(R)\). Then \(\card D\le\card P\). Apply
Proposition~\ref{prop:finite} with \(C_0=J\) and set \(T=T_L(C_U)\).
Counting \(U^2\) by its sum gives \(|U|^2=\sum_v r_{U,U}(v)
\le p^{32}18^{16}\). Thus \(|T|\le(L+1)|H||U|\le Jp^{16}\).
The location follows from the definition, and coverage follows from
Lemmas~\ref{lem:digits} and~\ref{lem:lift}.
For self-sums use \(L_0=R_0=H\) in Lemma~\ref{lem:digits}, with
both sets of words equal to \(U\). For mixed sums use \(L_0=\{0\}\),
\(R_0=H\), and the bound for \(D,U\). These give respective modular
bounds \(h^3 18^{16}\) and \(h^2 C\growth(p)\).
Lemma~\ref{lem:lift} with \(K=L+2\) converts both to integer bounds.
In particular, reducing \(P\) to distinct residues has caused no loss
of control over the multiplicities of its integer representatives.
\end{proof}

\section{Choosing the stages and counting their union}\label{sec:union}
\begin{lemma}\label{lem:sequence}
There exist primes \(p_k\ge64\), finite sets \(T_k\subseteq\N\)
(\(k\ge0\)), and one \(C>0\) such that
\(2p_k\le p_{k+1}\le8p_k\). At every \(k\), the five conclusions of
Proposition~\ref{prop:stage} hold for \(T=T_k\), \(p=p_k\), and
\(P=P_k:=\bigcup_{i<k}T_i\).
\end{lemma}
\begin{proof}
Choose an integer \(b\ge\max(p_\star,64)\). By Bertrand's postulate choose
\(b4^k<p_k\le2b4^k\), which gives both adjacent ratio bounds.
Start with \(P_0=\varnothing\). The inductive assertions are
\[
        |P_k|\le Jp_k^{16},\qquad a<(L+2)p_k^{32}\quad(a\in P_k).
\]
They permit the choice of \(T_k\) by Proposition~\ref{prop:stage}. For
\(P_{k+1}=P_k\cup T_k\), the size is at most \(2Jp_k^{16}\le Jp_{k+1}^{16}\).
Its elements satisfy the new location bound by monotonicity of the scales.
Recursion now gives the entire sequence with the same \(C\).
\end{proof}

Put \(M_k=p_k^{32}\), \(R=2(L+2)\), and \(S=\bigcup_{k\ge0}T_k\).
Call \(k\) active for \(n\) if \(M_k\le n<R M_k\).
\begin{lemma}\label{lem:active}
Every \(n\ge3M_0\) belongs to \(S+S\).
If \(a\in T_k\) and \(b\in P_k\cup T_k\), then \(k\) is active for \(a+b\).
There are at most \(R\) active indices for any \(n\).
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:sequence}, the scales at least double and
\(3M_{k+1}\le3\cdot8^{32}M_k\le(2L+3)M_k\).
For \(n\ge3M_0\), take the largest \(k\) with \(3M_k\le n\).
Then \(n<3M_{k+1}\le(2L+3)M_k\), so the coverage interval at \(k\)
contains \(n\). For the second assertion, \(a\ge M_k\) and both
\(a,b\) are less than \((L+2)M_k\). For the last assertion, if the
active set is nonempty, let \(m\) be its least index. Doubling yields
\(M_{m+j}\ge(j+1)M_m\) by induction. For \(m+j\) active we have
\((j+1)M_m\le n<RM_m\), so \(j<R\). This bounds the number of indices.
\end{proof}

\begin{lemma}\label{lem:union}
For the sequence of Lemma~\ref{lem:sequence} and every \(n\ge64\),
\[
                r_S(n)\le R(H_s+2H_m C)\growth(n).
\]
\end{lemma}
\begin{proof}
For a pair \((a,b)\) with sum \(n\), choose indices containing its two
summands and take their maximum \(k\). When the indices agree the pair
is counted by \(r_{T_k,T_k}\). When they differ, the smaller index
contributes an element of \(P_k\), and either orientation is possible.
Lemma~\ref{lem:active} gives the finite upper bound
\[
     r_S(n)\le \sum_{k\ {\rm active}}
               \bigl(r_{T_k,T_k}(n)+2r_{P_k,T_k}(n)\bigr).
\]
The union bound allows overlap between stages. For an active index
\(64\le p_k\le M_k\le n\). On \([64,\infty)\), \(\growth\) is increasing
and at least one. Indeed, for \(u=\log x>e\), the derivative of \(u/\log u\)
is positive and \(\log u\le u\).
Insert the stage bounds and sum over at most \(R\) indices.
\end{proof}

\begin{proof}[Proof of Theorem L]
Take \(S\) from Lemma~\ref{lem:sequence}. Each member is at least one
by its stage location. Lemma~\ref{lem:active} gives coverage from \(3M_0\)
on, while Lemma~\ref{lem:union} gives the stated upper bound from \(64\)
on, with a positive constant. Taking the larger threshold proves the theorem.
\end{proof}

\begin{proof}[Proof of Corollary T]
If \(x<M_0\), then \(S(x)=0\). Otherwise take \(k\) largest with
\(M_k\le x\). Only stages \(0,\ldots,k\) can contribute. Since
\(p_{i+1}\ge2p_i\),
\[
 S(x)\le J\sum_{i=0}^k p_i^{16}
       \le \frac{Jp_k^{16}}{1-2^{-16}}\le 2J\sqrt{x}.
\]
This estimate concerns the very union used in the proof of Theorem~L.
\end{proof}

We record one further consequence of the coverage intervals. Put
\(\eta=(2L+3)^{-1}\). For every \(n\ge3M_0\) there is a representation
\begin{equation}\label{eq:balanced}
 n=x+y,\qquad x,y\in S,\qquad \min(x,y)\ge\eta n .
\end{equation}
Indeed, the proof of Lemma~\ref{lem:active} chooses one stage \(T_k\)
with \(n<(2L+3)M_k\). Both summands from that stage are at least \(M_k\).

\section{A minimal basis with the same bounds}\label{sec:min}

Write \(u_S(n)\) for the number of representations \(n=x+y\) with
\(x\le y\) in \(S\). Thus
\(r_S(n)=2u_S(n)-\mathbf{1}_{\{n=2s\text{ for some }s\in S\}}\).
Erd\H{o}s and Nathanson \cite[Theorem~2]{en79} proved that
\(u_S(n)>c\log n\) for all sufficiently large \(n\), with
\(c>1/\log(4/3)\), suffices for \(S\) to contain a minimal basis.
Larsen and Larsen \cite[Theorem~1]{ll} constructed a basis with no
minimal subbasis despite \(u_S(n)>\varepsilon\log n\) for some
\(\varepsilon>0\) and all large \(n\). Larsen \cite[Theorem~1]{larsen}
realized all eight combinations of divergence of the representation
function, decomposition into two disjoint bases, and existence of a
minimal subbasis. Fang \cite{fang} constructed a minimal basis with a
unique unordered representation at \(2\cdot36^k+1\) for \(k\ge3\) and
\(\gg\sqrt n\) representations at all other sufficiently large \(n\).
Here we need a small upper bound at every target.

Erd\H{o}s and Nathanson \cite[proof of Theorem~1]{en89} and Larsen
\cite[\S3.2]{larsen} use recurring unique representations to force
individual elements into a minimal basis. For each \(s\in S\) we will keep several integers \(qs+d\), where \(q\)
is fixed and \(d\) is a small signed digit. At a sparse sequence of
values \(m\), we assign the digits to rule out every background
representation of \(qm\). For the earlier element \(a\) prescribed at this stage, we
adjoin \(qm-a\), making \(a+(qm-a)\) the unique unordered representation.
Repeating this for each \(a\) makes it indispensable. The issue is to preserve
coverage between these targets. Equation~\eqref{eq:balanced} is used
at precisely this step.

\subsection{Digit sets with prescribed zero sums}

\begin{lemma}\label{lem:digits-min}
Fix \(K\ge1\). Label \(2K\) types by \(1,\ldots,2K\) and add a type
\(*\). Call \(\{2j-1,2j\}\), \(1\le j\le K\), the forbidden pairs.
There are an integer \(B\ge1\) and digit sets \(D_i\subseteq
D_*\subseteq[-B,B]\cap\Z\) such that every \(D_i+D_j\) contains
all nonzero integers of \([-B,B]\), and \(0\in D_i+D_j\) exactly when
\(\{i,j\}\) is not forbidden. These statements include equal types.
\end{lemma}

\begin{proof}
There are \(R=\binom{2K+1}{2}-K=2K^2\) allowed unordered pairs of
numbered types, including repeated types. Assign each such pair
\(i\le j\) its own positive integer \(s\in[1,R]\). Reserve \(+s\) for
\(D_i\) and \(-s\) for \(D_j\). In particular each numbered type gets
both signs of one private magnitude.

For each magnitude in \([R+1,B]\) choose one sign independently and
uniformly, and let \(P\) consist of the signed digits so obtained.
For \(0<|t|\le B\) there are \(2B+1-|t|\ge B+1\) ordered pairs
\(a+b=t\) in \([-B,B]\). Discard those with \(|a|\le R\) or \(|b|\le R\),
and the possible diagonal. At least \(B-4R-2\) ordered pairs remain.
Each has \(|a|\ne|b|\), since \(t\ne0\). Regard each remaining
\emph{unordered} pair as an edge on its two magnitudes. Each magnitude
has degree at most two, since each of its two signs determines at most
one partner. Greedily selecting an edge removes at most three edges
including itself. We obtain a matching of size at least
\(J_0=\lfloor(B-4R-2)/6\rfloor\). The events that the required signs
are selected on its different edges are independent, each of probability
\(1/4\). Thus the chance that a particular \(t\) is missed by \(P+P\)
is at most \((3/4)^{J_0}\). Choose \(B\) so large that
\(2B(3/4)^{J_0}<1\). Some \(P+P\) then contains every required nonzero
digit, and it omits zero because \(P\) uses only one sign per magnitude.

Adjoin \(P\) to the reserved digits of each numbered type and take
\(D_*=\bigcup_{i=1}^{2K}D_i\). A zero sum can come only from opposite
reserved digits of the same magnitude. Among numbered types this gives
exactly the allowed pairs. The private magnitude of each type supplies
a zero sum with \(D_*\), and \(D_*+D_*\) also contains zero.
\end{proof}

\subsection{Choosing and protecting the witness sums}

Take \(C_0\ge1\) with \(S(x)\le C_0\sqrt{x}\), and fix an integer
\(K\ge8C_0^2\). We shall use the preceding lemma with this one \(K\)
at every stage. For any fixed integer \(F\ge1\), there are arbitrarily
large integers \(m\) with
\begin{equation}\label{eq:witness}
 1\le u_S(m)\le K,\qquad m\notin S+\{1,\ldots,F\},\qquad
 m\notin\{2s:s\in S\}.
\end{equation}
Indeed, \(\sum_{X\le m\le2X}u_S(m)\le S(2X)^2\le2C_0^2X\).
At most \(X/4\) candidates have \(u_S(m)>K\). The last two exclusions
cost at most \((F+1)S(2X)=O_F(\sqrt X)\) more. All sufficiently large
candidates already lie in \(S+S\).

Set \(q=2B+1\). Every integer has a unique expression \(qx+d\) with
\(-B\le d\le B\), and in the construction every such \(x\), called the
quotient, will be positive. A pair of these integers can sum to \(qm\)
only if the quotients sum to \(m\) and the digits sum to zero, since the
absolute digit sum is less than \(q\).

Choose an initial cutoff \(T\ge2\) large enough to contain a point of
\(S\). Give every \(s\in S\cap[1,T]\) the ordinary type \(*\). Whenever
\(s\) receives type \(j\), include all the \emph{background} elements
\(qs+D_j\). At the start of a stage all elements of quotient at most
\(T\) have been decided. Choose one included element \(a=qx+d\) with
\(x\le T\). The schedule for choosing it is specified below.

At stage \(i\), use \eqref{eq:witness} with
\(F=\lceil T/\eta\rceil\) to choose \(m_i>4(T+1)^2\).
Enumerate all unordered \(S\)-pairs summing to \(m_i\).
Their endpoints exceed \(F\), they have no diagonal, and they are
pairwise disjoint since the partner of each endpoint is determined.
Assign a different forbidden pair of types to the endpoints of each
pair. The bound \(u_S(m_i)\le K\) makes this possible. Give every
remaining unassigned \(s\in S\cap[1,m_i]\) type \(*\).
Finally include the single additional element
\[
                         b_i=q(m_i-x)-d .
\]
Its quotient \(m_i-x\) lies strictly between \(T\) and \(m_i\). It
cannot belong to \(S\), since \(1\le x\le F\) and \eqref{eq:witness}
excludes \(m_i\in S+\{1,\ldots,F\}\).
Freeze all choices through quotient \(m_i\), update \(T=m_i\), and
continue. Let \(A\) be the union of the included elements.

In the final set \(A\), the integer \(qm_i\) has the unique unordered
representation \(a+b_i\). Two background elements would require one of
the enumerated quotient pairs, all of which forbid digit sum zero.
An additional point from an earlier stage has quotient at most the
old cutoff \(T\), so \eqref{eq:witness} excludes a background partner.
Two earlier additional points have quotient sum at most \(2T<m_i\).
Every later additional point has quotient greater than \(m_i\).
Thus every representation uses \(b_i\), and its partner must be \(a\).
Their quotients differ.

\subsection{Coverage, minimality and the upper bounds}

Consider a large integer \(qm+t\) with \(|t|\le B\), and choose
\(m=x+y\) as in \eqref{eq:balanced}. If \(t\ne0\), digits on the two
background elements always supply \(t\) by Lemma~\ref{lem:digits-min}.
If \(t=0\) and \(m=m_i\), we have the protected representation just
proved. Suppose then that \(t=0\) and \(m\) is not a chosen witness
quotient. If either type is ordinary, the digits can sum to zero.
Two numbered types assigned at the same stage can be forbidden only
on the particular pair assigned those types, whose sum was \(m_i\).
Finally, if the two numbered types were assigned at different stages,
then at the start of the later stage the earlier endpoint was \(\le T\)
and the later one is \(>T/\eta\). This would give
\(\min(x,y)\le T<\eta(x+y)\), contrary to \eqref{eq:balanced}.
Thus in every case the required integer is represented.

At stage \(i=1,2,\ldots\), choose for \(a\) the included element of
rank \(1+v_2(i)\) in increasing order among the frozen elements, or
the smallest one if there are too few. Here \(v_2(i)\) is the exponent
of \(2\) dividing \(i\). All later elements exceed all frozen elements,
because intervals of digits for consecutive quotients are disjoint
and ordered. Each fixed rank in \(A\) therefore stabilizes and is then
chosen infinitely often. Removing its element destroys the infinitely
many corresponding sums \(qm_i\). This also applies to the additional
elements \(b_i\), proving minimality.

For a fixed pair of digits \(d,e\in D_*\), the background contribution
to \(r_A(n)\) is at most \(r_S((n-d-e)/q)\) when the argument is an
integer, and zero otherwise. There are at most \(|D_*|^2\) such pairs,
and \((n-d-e)/q=n/q+O(1)\). Their total is \(O(g(n))\).
At the next stage the old cutoff \(T=m_i\) is at least the previous
additional quotient \(z_i=m_i-x\). The new choice \(m_{i+1}>4(T+1)^2\)
therefore gives \(z_{i+1}>T^2\ge z_i^2\). Hence only \(O(\log\log(n+3))\) additional points
are at most \(n\). Each can enter at most two ordered pairs of sum
\(n\). Their total contribution is \(o(g(n))\). Finally,
\[
  A(x)\le |D_*|\,S\bigl((x+B)/q\bigr)+O(\log\log(x+3))=O(\sqrt x).
\]
All elements of \(A\) are positive. This proves Corollary~M.

\clearpage
\section{Formal verification}

Theorem~L and its thin-basis refinement are recorded in
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-03-000117&version=1}
{Palomar \texttt{PALOMAR-2026-12-03-000117}, version~1}.
The \href{https://github.com/Asaka-Astronage/erdos-logarithmic-representations}
{GitHub repository} provides build instructions and preserves the
\href{https://github.com/Asaka-Astronage/erdos-logarithmic-representations/tree/1255b77afe71f5fd83797b301e6c0fa810f2e3e7/palomar}{submitted source revision}.

In the namespace \code{LogBound}, \code{theorem_L_positive} asserts positivity of the elements, eventual coverage, and the eventual
pointwise inequality for one witness \(S\). The formal count uses first
summands \(a\le n\) with \(a,n-a\in S\). The declaration \code{r_eq_orderedPairs} identifies
this with the ordered count used here. The declaration
\code{ratio_tendsto_zero} gives the limit, and \code{theorem_L_thin}
gives coverage, the pointwise bound and the counting-function bound for
the same witness.

The 25 modules establishing Theorem~L, its limit consequence and
Corollary~T were rebuilt from source with Lean~4.37.0-rc1 for this paper.
The axiom reports for the three declarations list propositional
extensionality, classical choice and quotient soundness. An earlier
kernel check also accepted the exported proof terms for Theorem~L.
The formalization covers the construction through Corollary~T.
Corollary~M rests on the written proof in Section~\ref{sec:min}.

\section*{Authorship and use of AI}
OpenAI Codex (GPT-6.2 series) and Anthropic Claude produced the mathematical
constructions, the proofs and the text of this paper. Codex developed the
pointwise argument and its Lean formalization; Claude checked the argument and
the exported proof and formalized the limit and thinness statements. Lean~4
verified Theorem~L, its limit consequence and Corollary~T. A separate ChatGPT
review examined the written proof of Corollary~M, which is not formalized.
No human has checked the mathematics of this paper; the checks described above
are machine checks (Lean) and AI reviews. The human submitting author, Asaka
Astronage, takes responsibility for the submission, the references and this
disclosure.

\end{document}